\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.13in,vmargin=1.04in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={A nonlinearizable action of S3 on complex affine three-space},
 pdfauthor={Sayed Barez},pdfsubject={The finite-group linearization problem},
 pdfkeywords={polynomial automorphisms, affine three-space, finite groups, dihedral actions, locally nilpotent derivations}}
\newcommand{\A}{\mathbb A}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\EA}{\mathrm{EA}}
\newcommand{\Aut}{\mathrm{Aut}}
\newcommand{\Tame}{\mathrm{Tame}}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\id}{\mathrm{id}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\title{A nonlinearizable action of \(S_3\) on complex affine three-space}
\author{Sayed Barez}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We construct a faithful polynomial action of \(S_3\) on complex affine three-space that admits no polynomial linearization. The action has a unique fixed point and a semi-invariant coordinate. Every proper subgroup is separately linearizable. We rule out arbitrary polynomial conjugacies by passing a locally nilpotent derivation to a singular graded ring and then to a plane over a rational function field. The same construction works for every dihedral group of order \(2n\) with \(n\ge3\). Adding any one-dimensional representation preserves nonlinearizability, while adding the standard two-dimensional representation gives a linear action in explicit coordinates. Adding a trivial line makes the group tame and gives a nonlinearizable finite subgroup of the tame automorphism group of affine four-space.
\end{abstract}

\section{The action in three coordinates}

The finite-group linearization problem asks whether a finite subgroup of the
polynomial automorphism group of \(\A^d_\C\) is conjugate, by a polynomial
automorphism, to a subgroup of \(\GL_d(\C)\). In dimension three the following
pair of maps gives a negative answer.

Let \(\zeta\) be a primitive cube root of unity. In the coordinate ring
\(\C[t,w,z]\), set
\begin{equation}\label{eq:aux}
\begin{aligned}
 y&=w^2+(t+1)z,             &u&=(y^2-w)/2,\\
 x&=w+(t+1)u,               &v&=z-u(w+x),\\
 W&=x^2+2v,                 &Z&=-u-v(W+y).
\end{aligned}
\end{equation}
Define two endomorphisms by the following images of the generators.
\begin{equation}\label{eq:maps}
 r(t,w,z)=(t,\zeta w,\zeta^{-1}z),\qquad
 s(t,w,z)=(-t,W,Z).
\end{equation}
The only denominator in \eqref{eq:aux} is the constant two. All formulas are
polynomial on both planes \(t=1\) and \(t=-1\).

\begin{thm}\label{thm:s3}
The maps in \eqref{eq:maps} generate a faithful \(S_3\)-action on
\(\A^3_\C\) with the origin as its unique fixed point. Each proper
subgroup is polynomially linearizable. There is no polynomial
coordinate system in which \(r\) and \(s\) are simultaneously linear.
\end{thm}

We work with actions on the coordinate ring. A polynomial linearization
is a generating triple whose complex span is a representation of the group.
A \emph{variable} is a member of a polynomial coordinate system. A nonzero
polynomial is \emph{semi-invariant} if the group preserves the line it spans.
In \eqref{eq:maps}, \(t\) is a semi-invariant variable with sign character.

\subsection{Context and scope}
Finite group actions on the complex affine plane are linearizable
\cite[Proposition~2.5]{Lamy}. Freudenburg and Moser-Jauslin \cite{FMJ}
gave an explicit nonlinearizable \(S_3\)-action on \(\A^4_\C\).
For dihedral actions on total spaces of equivariant vector bundles see
Masuda \cite{Masuda}. Kraft and Russell \cite[Theorems~A and D]{KR} proved linearizability
on \(\A^3_\C\) for faithful actions of nonfinite reductive groups
and for reductive actions fixing a variable. They conjectured that the
latter conclusion extends to a semi-invariant variable
\cite[p.~781]{KR}. Theorem~\ref{thm:s3} disproves this extension.
For the distinction between polynomial and holomorphic changes of
coordinates see \cite{KKP}. Our conclusions concern polynomial conjugacy.

The example is birationally linear. In fact the functions \(t,x,y\)
of \eqref{eq:aux} give a linear model over the complement of the two
planes \(t=\pm1\). At those two values the variables \(x,y\) become
dependent in opposite ways. This loss of independence alone would
exclude only one proposed coordinate system. To exclude every polynomial
change, including one mixing \(t\) with \(w,z\), we use the behavior of
additive group actions under two filtrations.

\subsection{Further conclusions}
Write \(D_{2n}=\langle r,s\mid r^n=s^2=1,\ srs=r^{-1}\rangle\) for the
dihedral group of order \(2n\). Its standard plane representation \(V\)
has rotation weights \(1,-1\) modulo \(n\), and the reflection exchanges
the two basis vectors. A stabilization by a representation is the product
with that representation, with diagonal group action.

\begin{thm}\label{thm:dihedral}
For every \(n\ge3\) the action of \(D_{2n}\) in Section~\ref{sec:construction}
has the following properties.
\begin{enumerate}
\item It is nonlinearizable and its restriction to every abelian
subgroup is linearizable.
\item Its product with any one-dimensional representation is
nonlinearizable. Its product with \(V\) is linearizable.
\item Its product with a trivial line is a subgroup of
\(\Tame(\A^4_\C)\) in the displayed polynomial coordinates.
\end{enumerate}
\end{thm}

The tame group is generated by affine changes and elementary shears,
each adding a polynomial in the other coordinates to a single coordinate.
Lamy and Przytycki \cite[Corollary~B]{LP} proved that every finite
subgroup of \(\Tame(\A^3_\C)\) is linearizable. The last two assertions of
Theorem~\ref{thm:dihedral} give a negative answer in dimension four to
Lamy's Question~B \cite[pp.~3, 22--23]{Lamy}. Sections~\ref{sec:construction}
and \ref{sec:obstruction} contain a self-contained proof of the
nonlinearizability assertion in dimension three. Section~\ref{sec:restrictions} gives linearizing
coordinates for the restrictions and deduces the wildness of the
reflection in Corollary~\ref{cor:wild}. Sections~\ref{sec:stable}
and \ref{sec:tame} treat stabilization and tameness.

\section{Two exceptional fibers}\label{sec:construction}
Fix \(n\ge3\), put \(k=n-1\), and now let \(\zeta\) be a primitive \(n\)th
root of unity. Consider the ring
\begin{equation}\label{eq:ring}
 B=\C[t,x,y,u,v]\big/\big((t-1)u-x+y^k,\ (t+1)v-y+x^k\big).
\end{equation}
Define the images of the five generators by
\begin{equation}\label{eq:group}
\begin{aligned}
 r(t,x,y,u,v)&=(t,\zeta x,\zeta^{-1}y,\zeta u,\zeta^{-1}v),\\
 s(t,x,y,u,v)&=(-t,y,x,-v,-u).
\end{aligned}
\end{equation}
Since \(k\equiv-1\pmod n\), the rotation scales the relations and the
reflection interchanges them. The defining identities of \(D_{2n}\)
hold on all generators.

\begin{prop}\label{prop:ring}
The ring \(B\) is a polynomial ring in \(t,w,z\). In these variables the
rotation is diagonal with weights \(0,1,-1\). The action is faithful,
has exactly one fixed point, and its cotangent representation there is
the sum of the sign character and \(V\).
\end{prop}
\begin{proof}
Eliminate \(x\) by the first relation and change \(u\) to \(w=y^k-2u\).
Then
\[
    x=w+(t+1)u,\qquad u=(y^k-w)/2.
\]
The difference \(w^k-x^k\) is divisible by \(t+1\) in \(\C[t,w,y]\).
Replace \(v\) by
\[
  z=v-\frac{w^k-x^k}{t+1}.
\]
The second relation becomes \(y=w^k+(t+1)z\), which eliminates \(y\).
All the changes before elimination are polynomial changes with
polynomial inverses. This proves \(B=\C[t,w,z]\) and gives the stated
rotation weights.

A point fixed by \(r\) satisfies \(x=y=u=v=0\). For such a point the
condition of being fixed by \(s\) is \(t=0\). In the cotangent space
at the origin the linear parts of the relations give \(u=-x\) and
\(v=y\). The classes of \(t,x,y\) are independent, with \(r\) fixing \(t\)
and acting on \(x,y\) through distinct eigenvalues. The reflection
negates \(t\) and interchanges \(x,y\). This representation is faithful,
so the action is faithful.
\end{proof}

For \(n=3\) the last coordinate is \(z=v+u(w+x)\). Applying \(s\) gives
the formulas for \(W,Z\) in \eqref{eq:aux}. The degrees of the three
components of \(s\) are \(1,10,19\). Indeed \(y,u,x,v\) have degrees
\(2,4,5,9\), respectively, and the leading terms in \(W,Z\) come from
\(x^2,-vW\), respectively. Both generators have Jacobian determinant
one. Their determinants are constants by invertibility and take the
value one on the cotangent space at the origin.

For general \(n\), elimination
in the other direction gives
\[
 B[(t^2-1)^{-1}]=\C[t,(t^2-1)^{-1},x,y].
\]
Thus the action is linear on this invariant open subset in the sense
that the displayed identification intertwines it with the restriction
of a linear representation. The degeneracies in the two omitted fibers
are \(x=y^k\) at \(1\) and \(y=x^k\) at \(-1\).

\section{The obstruction to simultaneous linearization}\label{sec:obstruction}

A derivation \(\delta\) of a complex algebra is \emph{locally nilpotent}
if each element is killed by some positive power of \(\delta\).
A group \(G\) normalizes the line of a nonzero derivation if
\(g\delta g^{-1}=\eta(g)\delta\) for scalars \(\eta(g)\in\C^*\).
We show that \(G=D_{2n}\) normalizes no such line of locally nilpotent
derivations on \(B\). This condition is intrinsic under polynomial conjugacy.

\subsection{The weighted limit}

Assign weights \(1,1,1,k-1,k-1\) to \(t,x,y,u,v\) and let \(F_jB\)
consist of the images of polynomials of weight at most \(j\). Set
\(F_jB=0\) for \(j<0\). The action preserves this filtration.

\begin{lemma}\label{lem:graded}
There is a \(G\)-equivariant graded isomorphism
\begin{equation}\label{eq:graded}
 \gr B\simeq R=\C[t,x,y,u,v]/(tu+y^k,\ tv+x^k).
\end{equation}
The ring \(R\) is a domain. Every locally nilpotent derivation of \(R\)
kills \(t\).
\end{lemma}
\begin{proof}
Put \(A=\C[t,u,v]\). In \(B\), replace \(y^k\) by \(x-(t-1)u\)
and \(x^k\) by \(y-(t+1)v\). Each replacement lowers total degree
in \(x,y\) and never raises weight. Hence \(x^i y^j\) with
\(0\le i,j<k\) span \(B\) over \(A\). Eliminating \(x\) from
\eqref{eq:ring} also gives
\[
 B=A[y]\big/\big((y^k+(t-1)u)^k-y+(t+1)v\big).
\]
The relation is monic of degree \(k^2\). The spanning monomials are
independent because after substitution their leading powers of \(y\)
have the distinct exponents \(ki+j<k^2\). Their normal expressions
therefore compute the filtration degree exactly.

In \(R\) the same monomials form a free \(A\)-basis by monic division
in \(x\) and \(y\) separately. The natural map \(R\to\gr B\) induced
by the highest weight terms of the relations carries this basis to
the corresponding basis of the graded ring, proving \eqref{eq:graded}.
Since multiplication by \(t\) is injective, \(R\) embeds into
\(R[t^{-1}]=\C[t,t^{-1},x,y]\). This proves integrality.

The smooth locus of \(\Spec R\) is exactly \(t\ne0\). Indeed at \(t=0\)
both \(x,y\) vanish, and since \(k\ge2\) only the \(t\)-column of the
Jacobian of the two relations can be nonzero. The tangent dimension
is at least four there, whereas \(\dim R=3\).
For a locally nilpotent derivation \(\Delta\) and a smooth closed point
\(p\), every \(\exp(a\Delta)\), \(a\in\C\), preserves the smooth locus.
The polynomial
\[
              a\longmapsto (\exp(a\Delta)t)(p)
\]
therefore has no zeros in \(\C\). It is therefore constant. Its linear coefficient
vanishes on the dense smooth locus, giving \(\Delta t=0\).
\end{proof}

\subsection{Passing a derivation to the plane}

We recall the leading derivation argument. On a filtered domain with
a finite set of generators whose weighted representatives compute
the filtration, put
\[
 d=\max_{\delta b\ne0}\big(\deg(\delta b)-\deg b\big),
\]
where \(b\) ranges over the generators. The product rule gives
\(\delta F_j\subset F_{j+d}\). The induced degree-\(d\) derivation on
the associated graded ring is nonzero by a maximizing generator.
Its \(m\)th power on a class in degree \(j\) is induced by
\(\delta^m\) in degree \(j+md\), because any strict drop persists.
Thus local nilpotence passes to the leading derivation. So does
the identity \(g\delta g^{-1}=\eta(g)\delta\) when \(g\) preserves the
filtration. These arguments also apply with coefficients of weight
zero fixed by the derivation.

\begin{lemma}\label{lem:plane}
Over a field \(K\) of characteristic zero, every nonzero homogeneous
locally nilpotent \(K\)-derivation \(E\) of \(K[x,y]\) for total degree
kills exactly one line in \(Kx+Ky\).
\end{lemma}
\begin{proof}
In degree \(-1\) the derivation is a nonzero constant vector field,
which gives the assertion directly. In nonnegative degree the last
nonzero iterate on a moved variable is homogeneous of positive degree
and lies in the kernel. Over \(\overline K\) it splits into linear factors.
Each factor belongs to the kernel, since the degree in \(a\) of
\(\exp(aE)f\) is additive on nonzero products and is zero precisely
for \(Ef=0\). The kernel of \(E\) on the space of linear forms therefore
has dimension at least one after extending scalars. This dimension is
unchanged under extension by matrix rank. Killing two independent
linear forms would make \(E\) zero.
\end{proof}

\begin{prop}\label{prop:obstruction}
The group \(G\) normalizes no line spanned by a nonzero locally
nilpotent derivation on \(B\).
\end{prop}
\begin{proof}
Otherwise the weighted filtration gives such a derivation on \(R\).
By Lemma~\ref{lem:graded} it kills \(t\), hence extends to a nonzero
\(K\)-linear locally nilpotent derivation of
\[
   R\otimes_{\C[t]}K=K[x,y],\qquad K=\C(t).
\]
Localization preserves nonvanishing by integrality, and every
denominator is in the kernel. The group acts semilinearly over \(K\)
and preserves total degree in \(x,y\). Take the leading derivation a
second time for this degree. The resulting nonzero homogeneous
derivation \(E\) still spans a \(G\)-stable line.

Lemma~\ref{lem:plane} now gives a unique killed line in \(Kx+Ky\).
Conjugation scales \(E\), so the group must preserve this line.
The rotation fixes \(K\) and has distinct eigenvalues \(\zeta,\zeta^{-1}\).
Its only invariant lines are \(Kx\) and \(Ky\). The reflection exchanges
them, even allowing for \(t\mapsto-t\) on coefficients. This is impossible.
\end{proof}

\begin{proof}[Nonlinearizability in Theorems~\ref{thm:s3} and~\ref{thm:dihedral}]
A linearization would identify the space of linear coordinates with the
cotangent representation at the fixed point of Proposition~\ref{prop:ring}.
In particular there would be coordinates \(T,X,Y\) transforming like
\(t,x,y\) in \eqref{eq:group}. Translation in the \(T\)-direction gives
a normalized line spanned by \(\partial_T\). In fact
\[
                      (X^n-Y^n)\partial_T
\]
is a nonzero locally nilpotent derivation commuting with both generators,
since the coefficient and \(\partial_T\) both change sign under \(s\).
Transporting either line to \(B\) contradicts Proposition~\ref{prop:obstruction}.
The argument places no condition on the image of \(t\) under a proposed
conjugacy.
\end{proof}

\section{Linearization of the restrictions}\label{sec:restrictions}

For an individual reflection, an elementary change in the generic plane
can be chosen to match the two exceptional fibers simultaneously. We
construct it explicitly.

\begin{prop}\label{prop:abelian}
Every abelian subgroup of \(G\) acts linearly in a suitable polynomial
coordinate system of \(B\).
\end{prop}
\begin{proof}
The rotation subgroup is diagonal in \(t,w,z\). Any abelian subgroup
containing \(\sigma=r^j s\) is generated by this reflection and some
subgroup of the central rotations, since a rotation commutes with
\(\sigma\) exactly when its square is the identity.

Put \(X=x,\ Y=\zeta^{-j}y,\ c=\zeta^{-j}\), so \(\sigma\) exchanges \(X,Y\)
and sends \(t\) to \(-t\). The presentation inside \(\C(t)[X,Y]\) becomes
\[
 B=\C\left[t,X,Y,\frac{X-cY^k}{t-1},\frac{Y-cX^k}{t+1}\right].
\]
Set \(a=(1-t)/2,\ b=(1+t)/2\) and \(\ell=aX+bY\). Define
\[
     X'=X-bct\ell^k,\qquad Y'=Y+act\ell^k .
\]
These formulas preserve \(\ell\), so changing both increment signs
gives their polynomial inverse over \(\C[t]\). The reflection interchanges
\(X',Y'\). At \(t=1\) we have \(X'=X-cY^k\), and at \(t=-1\) we have
\(Y'=Y-cX^k\). These two congruences in the polynomial ring give
\begin{equation}\label{eq:refcoords}
             B=\C\left[t,\frac{X'}{t-1},\frac{Y'}{t+1}\right].
\end{equation}
Indeed, adjoining these two fractions to \(\C[t,X,Y]\) gives the
displayed presentation of \(B\), and their multiples recover \(X',Y'\).
The three generators in \eqref{eq:refcoords} are algebraically independent
by transcendence degree. The reflection negates \(t\) and interchanges
the fractions with minus signs. If \(n\) is even, the central half-turn
negates both fractions because \(k=n-1\) is odd. This proves the assertion.
\end{proof}

Every proper subgroup of \(S_3\) is cyclic, completing Theorem~\ref{thm:s3}.

\begin{cor}\label{cor:wild}
The reflection \(s\) in the coordinates \(t,w,z\) is a wild polynomial
involution, although it is polynomially conjugate to a linear involution.
\end{cor}
\begin{proof}
If \(s\) were tame, the linear rotation \(r\) and \(s\) would generate
a finite tame subgroup of \(\Aut(\A^3_\C)\). The linearization theorem
of Lamy and Przytycki \cite[Corollary~B]{LP} would contradict
Proposition~\ref{prop:obstruction} and the linear-model argument above.
\end{proof}

\section{The least dimension of a stabilizing representation}\label{sec:stable}

\begin{prop}\label{prop:stable}
The action on \(B\) remains nonlinearizable after the addition of any
one-dimensional representation. Its product with \(V\) is linearizable.
\end{prop}
\begin{proof}
\emph{The lower bound.}
Adjoin one variable \(q\) with \(gq=\chi(g)q\), where \(\chi\) is
an arbitrary character of \(G\). We claim that
\begin{equation}\label{eq:intersection}
       \bigcap_{\delta}\ker(\delta:B[q]\longrightarrow B[q])=B ,
\end{equation}
where the intersection is over the nonzero locally nilpotent derivations
whose lines are normalized by \(G\).

Suppose such a \(\delta\) moves some element of \(B\).
Filter by \(q\)-degree, using \(t,w,z\) in degree zero. Its nonzero
leading derivation \(\Delta\) has shift \(j\ge0\) and remains normalized.
The element \(\Delta q\) has \(q\)-degree \(j+1\) if nonzero,
so \(q\) divides it. This forces \(\Delta q=0\). Indeed for any
locally nilpotent derivation \(D\), the order
\(\max\{i:D^if\ne0\}\) on nonzero elements is additive on products
and drops by one under a nonzero differentiation. A nonzero multiple
of \(q\) cannot have smaller order than \(q\).
It follows that
\[
             \Delta|_B=q^j D_0,\qquad \Delta q=0
\]
for a nonzero derivation \(D_0\) of \(B\). The formula for iterates
gives local nilpotence of \(D_0\). If \(\Delta\) transforms by
\(\eta\), then \(D_0\) transforms by \(\eta\chi^{-j}\),
contradicting Proposition~\ref{prop:obstruction}. Thus every such
\(\delta\) kills \(B\). Since \(\partial_q\) is itself normalized,
\eqref{eq:intersection} follows.

The left side is invariant under equivariant changes of coordinates.
A linear model would have two character summands in its cotangent
representation, from \(t\) and \(q\). The two corresponding partial
derivatives would each span a normalized line, even when the characters
coincide. Their common kernel has transcendence degree two.
This contradicts \eqref{eq:intersection}, whose right side has
transcendence degree three.

\smallskip
\noindent\emph{The upper bound.}
Take a second pair \(a,b\) transforming like \(x,y\), and put
\(A=\C[t,x,y,a,b]\subset B[a,b]\). We construct a \(G\)-equivariant
automorphism \(H\) of \(A\) over \(\C[t]\) specializing at \(t=1\) to
\[
             (x,y,a,b)\longmapsto (x-y^k,y,a,b).
\]
Equivariance then gives \((x,y-x^k,a,b)\) at \(t=-1\).
Write \(e(t)=(1+t)/2\). Consider the shears
\[
 \begin{aligned}
 U_\lambda:&& a&\longmapsto a+\lambda e(-t)x,&
 b&\longmapsto b+\lambda e(t)y,\\
 V_\mu:&& x&\longmapsto x+\mu e(t)b^k,&
 y&\longmapsto y+\mu e(-t)a^k.
 \end{aligned}
\]
All unlisted variables are fixed. These commute with the action by
\(k\equiv-1\pmod n\) and the exchange rule for \(s\).
At \(t=1\) the ring automorphism \(U_\lambda V_\mu U_\lambda^{-1}\)
adds \(\mu(b+\lambda y)^k\) to \(x\) and fixes \(y,a,b\).
Take the product of these conjugates for \(i=0,\ldots,k\) with
\[
         \lambda_i=i,\qquad
         \mu_i=-\frac{(-1)^{k-i}}{k!}\binom{k}{i}.
\]
The \(k\)th finite difference of \((b+\lambda y)^k\) is \(k!y^k\).
Thus this product, in increasing order of \(i\), gives the desired \(H\).

Write \(X=H(x),Y=H(y),A_1=H(a),B_1=H(b)\). The specializations give
\(X\equiv x-y^k\bmod(t-1)\) and \(Y\equiv y-x^k\bmod(t+1)\).
Consequently
\begin{align*}
 B[a,b]
   &=A\left[\frac{x-y^k}{t-1},\frac{y-x^k}{t+1}\right]
     =A\left[\frac X{t-1},\frac Y{t+1}\right]\\
   &=\C\left[t,\frac X{t-1},\frac Y{t+1},A_1,B_1\right].
\end{align*}
These five generators are algebraically independent by transcendence
degree. The reflection exchanges the two fractions with minus signs
and exchanges \(A_1,B_1\). The rotation is diagonal. This gives the
asserted polynomial linearization.
\end{proof}

\section{The tame subgroup in dimension four}\label{sec:tame}

We prove that the product with a trivial line is tame. The lower bound
in Proposition~\ref{prop:stable} will still obstruct every polynomial
linearization. The proof uses elementary factorizations on two principal
open sets in the \(t\)-line. We give the patching argument because the
number of variables must stay fixed. Compare the stable localization
theorem of Berson, van den Essen and Wright \cite[Theorem~4.14]{BEW}.

\subsection{Patching elementary maps}

In the remainder of this section we compose polynomial maps on column
vectors, applying the rightmost map first. Let \(R\) be a domain containing
\(\Q\). Write \(\EA_m(R)\) for the group generated by elementary shears
on \(m\) variables over \(R\), and \(R_d=R[1/d]\) for \(0\ne d\in R\).

\begin{lemma}\label{lem:dilate}
Suppose \(m\ge3\), \(D\in\EA_m(R_d)\), and \(J\ge1\).
For all sufficiently large \(N\), every elementary shear \(E\) of
degree at most \(J\) with increment in \(d^N R[\mathbf x]\)
satisfies \(D E D^{-1}\in\EA_m(R)\).
\end{lemma}
\begin{proof}
Use the auxiliary group \(\mathcal U_M\) generated by maps of the form
\begin{equation}\label{eq:shear}
       p\longmapsto p+c\,\ell(p)^k u,\qquad c\in d^M R,\quad k\ge0,
\end{equation}
where \(u\) is a nonzero rational vector and \(\ell\) is a nonzero rational
linear form annihilating \(u\). Rational changes of basis preserve the class of maps
\eqref{eq:shear}, hence also this group. Polarization expresses any elementary increment divisible by \(d^M\)
in this form, without increasing the degrees of the factors. Indeed
\[
 j! L_1\cdots L_j=\sum_{I\subseteq\{1,\ldots,j\}}
       (-1)^{j-|I|}\left(\sum_{i\in I}L_i\right)^j
 \quad (j\ge1).
\]
Conversely a rational determinant-one change of basis straightens \(u\)
to a coordinate vector. Such changes are elementary, so
\(\mathcal U_0=\EA_m(R)\).

By the same polarization over \(R_d\) we can treat one conjugating
factor \(D(p)=p+c\ell(p)^k u\) at a time, with \(d^a c\in R\).
Write \(E(p)=p+h\,m_0(p)^j v\), where \(m_0(v)=0,\ h\in d^N R\)
and \(j\le J\). We show that \(D E D^{-1}\) is a product of generators
of \(\mathcal U_M\) of uniformly bounded degrees for large \(N\).

If \(m_0(u)=0\), the conjugate consists of the shear in direction \(u\)
with increment
\[
 c\big[(\ell+h\,m_0^j\ell(v))^k-\ell^k\big]
\]
followed by \(E\). Both forms annihilate \(u\), and the increment is
divisible by \(d^{N-a}\). If \(\ell(v)=0\), the conjugate is a shear
in direction \(v\) with increment
\(h(m_0-c\,m_0(u)\ell^k)^j\), divisible by \(d^{N-aj}\).

When both cross-values are nonzero, take a rational basis starting
with \(u,v\) and completed by a basis of \(\ker\ell\cap\ker m_0\).
In this basis \(D\) adds \(c'y^k\) to \(x\), and \(E\) adds
\(h'x^j\) to \(y\), with \(d^a c'\in R,\ h'\in d^N R\).
Use a third coordinate \(z\). Write \(h'=d^p h''\) with
\(p=\lfloor N/2\rfloor\). Then
\[
 E=B_0 A_0 B_0^{-1} A_0^{-1},\qquad
 A_0:z\longmapsto z+h''x^j,\qquad B_0:y\longmapsto y+d^p z.
\]
This identity follows by substitution. Conjugating \(A_0\) and \(B_0\)
by \(D\) uses the two cases already proved. Thus \(N-p-aj\ge M\)
and \(p-a\ge M\) suffice in this case.

In all cases \(N\ge2(M+a(J+1)+1)\) suffices, and after polarization
the individual degrees are at most \((k+1)(J+1)\).
For a word \(D=D_1\cdots D_l\), first propagate these degree bounds
from right to left starting at \(J\). Then work from left to right,
starting with desired output divisibility zero, to choose the necessary
input divisibility for each factor. The resulting \(N\) works for the
whole word.
\end{proof}

\begin{prop}\label{prop:patch}
Let \(F\) be an automorphism in \(m\ge3\) variables over \(R\) fixing the
origin with identity linear part. Suppose \(d_1,\ldots,d_l\) generate
the unit ideal and over each \(R_{d_i}\) the map is a product of
elementary shears, permutations and invertible diagonal maps. Then
\(F\in\EA_m(R)\).
\end{prop}
\begin{proof}
Set \(F_T(\mathbf x)=T^{-1}F(T\mathbf x)\). This and its inverse are
polynomial in \(T\), with \(F_0=\id\) and \(F_1=F\).
Locally, center each factor in the given word by translating its input
and output by the successive images of the origin. These translations
cancel between factors, and the centered factors are still shears or
linear maps. Scaling them as for \(F_T\) now uses only nonnegative
powers of \(T\). Split off their linear parts and move these to one
end. Each is a permutation, a diagonal unit or an elementary linear
map, hence normalizes the elementary subgroup. Their total product
is the identity. Thus \(F_T\in\EA_m(R_{d_i}[T])\).

Fix \(d=d_i\), write \(F_T=e_1(T)\cdots e_q(T)\) locally as a word
of elementary shears, and put \(p_j=e_1(T)\cdots e_{j-1}(T)\).
Cancelling adjacent factors gives
\[
 F_{T+d^NU}F_T^{-1}
   =\prod_{j=1}^q p_j\big(e_j(T+d^N U)e_j(T)^{-1}\big)p_j^{-1}
\]
in increasing order of \(j\). The inner shears have bounded individual
degrees in \(\mathbf x\), and their increments lie in
\(d^{N-b}R[T,U,\mathbf x]\) for a fixed denominator exponent \(b\).
Lemma~\ref{lem:dilate} over \(R[T,U]\) places the product in
\(\EA_m(R[T,U])\) for sufficiently large \(N\), since the prefixes
are independent of \(N\). Equality can be checked after inverting
\(d\) because \(R\) is a domain.

Choose such an \(N_i\) for each \(i\) and write
\(1=\sum_i\lambda_i d_i^{N_i}\) in \(R\). Substitute \(U=\lambda_i\)
and \(T=\sum_{j<i}\lambda_jd_j^{N_j}\) in the respective products.
Multiplying in reverse order telescopes from \(F_0\) to \(F_1\).
\end{proof}

\subsection{Application to the reflection}

\begin{prop}\label{prop:tame}
Adjoin one variable \(q\) fixed by \(G\). In the polynomial coordinates
\(t,w,z,q\) every member of \(G\) acts tamely.
\end{prop}
\begin{proof}
The rotation is diagonal. To treat \(s\), put \(R=\C[t]\),
\(a=(1-t)/2,\ b=(1+t)/2\), \(P(\xi)=\xi^k\), and use \(W=w,\ Z=2z\)
in this calculation. In particular \(W,Z\) now denote the input
coordinates. With the parameter \(t\) fixed, define \(F_t(W,Z)=(W',Z')\)
by
\begin{equation}\label{eq:reflection}
 \begin{aligned}
 Y&=P(W)+bZ,             & X&=aW+bP(Y),\\
 W'&=(Y-aP(X))/b,        & Z'&=(X-P(W'))/a.
 \end{aligned}
\end{equation}
Indeed \(Y=y,\ X=x\), and applying \(s\) to the first two identities
gives the last two, since \(s\) exchanges \(a,b\). Thus the quotients
are polynomials by Proposition~\ref{prop:ring}. The full reflection is
\((t,W,Z)\mapsto(-t,F_t(W,Z))\), so \(F_{-t}F_t=\id\).
We show that \(F_t\) with an extra fixed \(q\) is tame over \(R\).

First invert \(a\). Set
\[
 U=W+(b/a)P(Y)=X/a,\qquad
 V_0=Z+\frac{P(W)-P(U)}{b}.
\]
This change with \(q\) fixed is tame over \(R_a\). To see it, write
\[
 D_h(W,Z)=\left(W+bh,\ Z+\frac{P(W)-P(W+bh)}{b}\right).
\]
The divided difference is polynomial. For \(h\) depending on \(Y,q\)
this transformation fixes \(Y,q\) and the parameters add.
The maps \(D_{\pm q}\) are triangular in the order \(q,W,Z\).
Let \(\tau\) add \(P(Y)/a\) to \(q\). In the convention of composition
of point maps we have
\[
          D_{-q}\,\tau^{-1} D_q\,\tau=D_{P(Y)/a}.
\]
In fact \(D_q\) preserves \(Y\), so \(\tau^{-1}\) restores \(q\) and the
last operation cancels the \(q\)-part of the parameter.
This proves the assertion about \(U,V_0\).

To finish the local factorization use
\[
          W'=V_0+\frac{P(U)-aP(aU)}b,\qquad
          Z'=U-P(W')/a .
\]
The first quotient is polynomial because \(1-a=b\) divides
\(1-a^{k+1}\). These changes use shears and a swap. Inverting \(b\)
instead gives the other local factorization by \(F_t=F_{-t}^{-1}\).
All linear factors in both factorizations are products of permutations,
diagonal units and elementary linear maps.

The origin of the plane is fixed by \(F_t\). Its linear part is the
swap, by \eqref{eq:reflection} and \(k\ge2\). Compose with that swap
and apply Proposition~\ref{prop:patch} in the three variables \(W,Z,q\)
over \(R\), using \(a+b=1\). The resulting elementary shears over
\(\C[t]\) are elementary in four variables over \(\C\). Restoring
the swap, the negation of \(t\), and the rescaling \(Z=2z\) proves
the claim.
\end{proof}

Propositions~\ref{prop:obstruction}, \ref{prop:abelian},
\ref{prop:stable} and \ref{prop:tame} complete the proof of
Theorem~\ref{thm:dihedral}. For \(n=3\), adding a trivial line makes
the reflection tame
while the six-element subgroup remains nonlinearizable even in the full
polynomial automorphism group of four-space.

\end{document}